\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The Real Model Case of a Geometric Reformulation of Serre's Uniformity Conjecture},
  pdfauthor={Junmin Yan},pdfsubject={Galois representations, genus two Jacobians and the prime bound 37},
  pdfkeywords={Serre's uniformity conjecture, elliptic curves, Jacobians, isogenies}}
\newtheorem{thm}{Theorem}[section]
\newtheorem*{criterion}{Uniformity criterion}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\qb}{\overline{\Q}}
\newcommand{\GQ}{G_{\Q}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\LL}{\mathcal L}
\newcommand{\XX}{\mathcal X}
\newcommand{\Oh}{\mathrm O(H,\Z)}
\newcommand{\arp}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doinum}[1]{\mbox{\href{https://doi.org/#1}{doi:#1}}}
\newcommand{\sm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\eps}{\varepsilon}
\begin{document}
\title[Real models and Serre's uniformity conjecture]{The Real Model Case of a Geometric\\ Reformulation of Serre's Uniformity Conjecture}
\author{Junmin Yan}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan 430072, China}
\email{glorysensitives@gmail.com}
\date{}

\begin{abstract}
Let $E/\mathbf Q$ be a non-CM elliptic curve, and let $d_E(A)$
be the least degree of a geometric isogeny $E^2\to A$.
We consider genus two curves $Y/\mathbf Q(i)$ whose Jacobians are
geometrically isogenous to $E^2$. For a prime $p>37$, the mod $p$
representation of $E$ fails to be surjective if and only if $p$
divides $d_E(\operatorname{Jac}Y)$ for some such $Y$. For every
such curve admitting a real model, all prime divisors of the
minimum are at most $37$. We give a curve over $\mathbf Q$
attaining the bound. More generally, for principally
polarized surfaces admitting a real model and having field of moduli
contained in a totally real number field with no cubic subfield, the
primes $p\ge 11$ that occur are exactly the rational isogeny primes
of $E$ in this range. If $E$ admits a rational isogeny of degree
$11$, $17$ or $37$, we classify these polarized surfaces for every
totally real field, allowing cubic subfields.
\end{abstract}
\maketitle

\section{Introduction}

Fix an algebraic closure $\qb\subset\C$ of $\Q$ and a non-CM
elliptic curve $E/\Q$. For an abelian surface $A/\qb$ isogenous
to $E^2$, put
\[
 d_E(A)=\min\{\deg f:f\colon E^2\longrightarrow A
                   \text{ is an isogeny over }\qb\}.
\]
We impose no compatibility with polarizations on $f$. The set of
all such degrees is $d_E(A)$ times the set of positive squares
(\S\ref{sec:lattice}). Thus the primes dividing $d_E(A)$ are
precisely those dividing the degree of every isogeny from $E^2$
to $A$. We ask which of these primes can occur when a principal
polarization on $A$ satisfies a field of moduli condition.

For a number field $K\subset\qb$, write $G_K=\Gal(\qb/K)$.
Let $\XX_E(K)$ be the set of geometric isomorphism classes of
principally polarized abelian surfaces $X=(A,\lambda)$ in this
isogeny class satisfying both of the following conditions.
\begin{enumerate}
\item $X$ admits a model over $\R$ for the chosen embedding.
\item $X^\sigma\simeq X$ as polarized abelian varieties for every
      $\sigma\in G_K$.
\end{enumerate}
The second condition says that the field of moduli of the
polarized surface is contained in $K$. It requires no compatibility
among the isomorphisms. When $K\subset\R$, a $K$-model implies
both conditions. All curves below are smooth, projective and
geometrically connected. We equip Jacobians with their canonical
principal polarizations.

\newpage
\begin{thm}\label{main}
Let $K$ be a totally real number field containing no cubic subfield. For every
prime $p\ge 11$ the following are equivalent.
\begin{enumerate}
\item Some $(A,\lambda)\in\XX_E(K)$ satisfies $p\mid d_E(A)$.
\item The curve $E$ admits a cyclic $p$-isogeny over $\Q$.
\item There is a genus two curve $Y/\Q$ with $\Jac Y$
geometrically isogenous to $E^2$ and $d_E(\Jac Y)=p$.
\end{enumerate}
\end{thm}

The main implication is $(1)\Rightarrow(2)$. Its key ingredient
is a restriction on the part of $d_E(A)$ prime to $p$. Suppose
that $p\mid d_E(A)$ and the image on $E[p]$ is the normalizer of
a nonsplit Cartan subgroup. We prove in Proposition~\ref{nonsquare}
that real descent forces
\[
 d_E(A)=p^{2s}m,\qquad p\nmid m,\qquad \leg{m}{p}=-1 .
\]
A prime occurring to odd order in $m$ then gives a cyclic isogeny
over $K$. The possible Galois orbits of its kernel account for the
hypothesis on cubic subfields.

\begin{cor}\label{bound}
Let $K$ be as in Theorem~\ref{main}. Every prime divisor of
$d_E(A)$ for $(A,\lambda)\in\XX_E(K)$ belongs to
\[
                    \{2,3,5,7,11,13,17,37\}.
\]
As $E$ varies, every prime on this list occurs for a genus two
Jacobian over $\Q$. In particular, the smooth projective models of
\begin{equation}\label{example}
\begin{aligned}
 E&\colon v^2=u^3+317u^2+25283u-1,\\
 Y&\colon y^2=x^6+317x^4+25283x^2-1
\end{aligned}
\end{equation}
satisfy $d_E(\Jac Y)=37$.
\end{cor}

The subfield hypothesis holds whenever $3\nmid[K:\Q]$.
Proposition~\ref{allreal} gives the exact obstruction in the
nonsplit case over an arbitrary totally real field. It involves
the field of definition of a point of order two on $E$. In
Corollary~\ref{cubic} we exhibit infinitely many $j$-invariants
for which the implication $(1)\Rightarrow(2)$ fails at $p=11$
over a suitable totally real cubic field.

\subsection*{Classification at the three positive-genus levels}
The primes $11,17,37$ are the levels $p$ for which $X_0(p)$ has
positive genus and a noncuspidal rational point without complex
multiplication. For a fixed $E$ admitting such an isogeny, the next
result describes the entire set $\XX_E(K)$. It counts geometric
polarized classes, so different twists of the same class contribute
only once.

\begin{thm}\label{count}
Suppose $E$ has a rational $p$-isogeny for $p\in\{11,17,37\}$.
For every totally real number field $K$, all classes in
$\XX_E(K)$ have models over $\Q$. The table gives the number
of classes for each value of $d_E(A)$. No other degrees occur.
\[
\begin{array}{c|rrrrrr}
\toprule
p\ \backslash\ d_E(A) & 1&4&p&4p&p^2&4p^2\\
\midrule
11&1&1&3&0&1&1\\
17&1&1&3&1&1&1\\
37&1&1&2&1&1&1\\
\bottomrule
\end{array}
\]
Exactly one class in each of the columns $1,p,p^2$ is a polarized
product. All the remaining classes are polarized Jacobians of
genus two curves over $\Q$.
\end{thm}

In particular, if $37$ divides the minimum for a genus two Jacobian
under the hypotheses of Theorem~\ref{main}, the minimum is $37$,
$148$ or $5476$. For fixed $E$ admitting a rational $37$-isogeny,
each value corresponds to one geometric curve by Torelli.

\subsection*{Serre's uniformity conjecture}
Write
$\rho_p\colon G_{\Q}\to\GL(E[p])$ for the action of the absolute
Galois group on the points of order dividing $p$. Serre proved
that $\rho_p$ is surjective for all sufficiently large primes
$p$ and asked whether the threshold could be chosen independently
of $E$ \cite[\S4.2, Th\'eor\`eme~2, and \S4.3]{S72}. In 1981 he
asked more precisely whether $p\ge41$ suffices over $\Q$
\cite[\S8.4, p.~199, Question~2]{S81}. The latter question concerns
the $p$-adic image, for which surjectivity is equivalent to
surjectivity modulo $p$ when $p\ge5$ \cite[\S8.4, Lemme~15]{S81}.
We call the assertion for every $p>37$ the \emph{sharp form} of
Serre's uniformity conjecture over $\Q$.

Over the fixed field $\Q(i)$ we can detect failure of surjectivity
at each prime $p>37$ by means of the same minimum.

\begin{criterion}
Fix $E/\Q$ as above and a prime $p>37$. The following conditions
are equivalent.
\begin{enumerate}
\item The representation $\rho_p$ is not surjective.
\item There exists a genus two curve $Y/\Q(i)$ with
$\Jac Y$ geometrically isogenous to $E^2$ and $p\mid d_E(\Jac Y)$.
\item Such a curve exists with $d_E(\Jac Y)=p^2$.
\end{enumerate}
\end{criterion}

We prove the criterion in \S\ref{imag}. For any $B\ge37$,
surjectivity for every non-CM $E/\Q$ and every prime $p>B$ is
therefore equivalent to the uniform bound $B$ on the prime
divisors of $d_E(\Jac Y)$ as $E$ and $Y/\Q(i)$ vary subject to
the isogeny condition in (2). Taking $B=37$ gives the sharp
conjecture. The existence of some such $B$ is Serre's original
question over $\Q$.

Suppose now that $Y/\Q(i)$ admits a real model. Its geometric
class is fixed by $G_{\Q(i)}$ and by complex conjugation. Together
these generate $\GQ$, so $\Jac Y$ belongs to $\XX_E(\Q)$.
Corollary~\ref{bound} proves the bound $37$ for this class of
curves. In particular, if $\rho_p$ fails to be surjective at some
$p>37$, every curve witnessing (2) or (3) of the criterion must
lack a real model.

\subsection*{Galois images and auxiliary isogenies}
Three kinds of Galois orbits enter the proof. A fixed line in
$E[p]$ is the kernel of a rational cyclic $p$-isogeny. Mazur's
theorem \cite[Theorem~1]{Ma} and the rational points on the
relevant modular curves give the list in \S\ref{arith}. The
two noncuspidal rational points of $X_0(37)$ studied by Mazur
and Swinnerton-Dyer \cite[\S5]{MSD} give the $j$-invariants of
the elliptic quotients in \eqref{example}.

An invariant pair of distinct $\F_p$-lines puts the image in a
split Cartan normalizer. For a non-CM curve over $\Q$ this can
happen only for $p\le7$, by Balakrishnan, Dogra, M\"uller,
Tuitman and Vonk \cite[Theorem~1.2]{BD1}, building on
\cite{BP} and \cite[Corollary~1.2]{BPR}. A pair of conjugate lines over $\F_{p^2}$ leads to a nonsplit Cartan
normalizer. For $p>37$, the full normalizer is the only possible
proper image, by Furio and Lombardo \cite[Theorem~1.5]{FL}.
Their result rules out the index-three alternative in
\cite[Proposition~1.13]{Z} and completes the large-prime analysis
of Le Fourn and Lemos \cite[Theorem~1.2]{LFL}. See also
\c Turca\c s \cite[\S1]{T} for the relation of these image
problems to uniformity.

In the nonsplit case, total reality limits the orbit of any
auxiliary isogeny kernel of odd prime order to at most two lines.
For $p>37$, Lemos \cite[Theorem~1.1]{L1},
\cite[Theorem~1.4]{L2} excludes such orbits. At the smaller
levels we use his integrality results, explicit modular
parametrizations and a finite Frobenius calculation
(Lemma~\ref{auxiliary} and Appendix~\ref{cert}). This calculation
only concerns curves with an additional small orbit.

\subsection*{Polarizations, gluing and descent}
Lange \cite[Theorem~5.1]{La} counts principal polarizations on a
product of isogenous elliptic curves in terms of binary quadratic
forms. Rosen and Shnidman \cite[Theorem~4.2]{RS} describe the
N\'eron--Severi group of such a product. For a prime degree
isogeny $E\to E'$, \c Turca\c s \cite[\S3]{T} uses the
principal polarizations on $E\times E'$ to study uniformity.
These forms account for the column of degree $p$ in
Theorem~\ref{count}. To classify the whole geometric isogeny
class, we keep track of both a form $H$ on $\Hom_{\qb}(E,A)$
and the kernel $B$ of its evaluation map. The restrictions on
$B$ in \S\ref{six} exclude other degrees and determine when a
class with even minimum descends to $\Q$. For a related field of
moduli problem concerning squares of CM elliptic curves, see
G\'elin, Howe and Ritzenthaler \cite{GHR}.

The quotient of a product by the graph of an anti-isometry of
torsion groups carries a natural principal polarization. We use
this construction of Frey and Kani \cite[\S1]{FK} and, at
level two, the description of Howe, Lepr\'evost and Poonen
\cite[Propositions~3 and 4]{HLP}. Djukanovi\'c
\cite[Proposition~2.4]{Dj} gives a criterion for gluing induced
by a cyclic isogeny to yield a Jacobian. For \eqref{example} we
compute how the gluing affects the minimum from the fixed
source $E^2$.

The closest antecedent of the uniformity criterion is
\c Turca\c s \cite[Theorem~1.3 and \S4]{T}. Assuming weak
Bombieri--Lang, he proves uniform containment of
$\SL_2(\F_p)$ over number fields of bounded degree. We use his
norm $-1$ graphs and their isomorphism criterion
\cite[Lemmas~4.1 and 4.2]{T}. Our additional steps are to
prove that these graphs exhaust the classes of minimum $p^2$
with rational field of moduli for $p>37$, to identify their
common descent obstruction, and to descend them to the single
field $\Q(i)$. The converse excludes divisibility by $p$ for
every minimum when $\rho_p$ is surjective. The equivalence itself
uses no form of Bombieri--Lang. For a reformulation in terms of
adelic indices, see Zywina \cite[Theorem~1.4]{ZI}.

For references with arXiv identifiers, theorem numbers refer
to the versions listed in the bibliography.

\section{The lattice of maps and its kernel}\label{sec:lattice}

Let $X=(A,\lambda)$ be a principally polarized abelian surface
in the geometric isogeny class of $E^2$. The group
$\LL=\Hom_{\qb}(E,A)$ is free of rank two. Indeed, a geometric
isogeny $A\to E^2$ embeds it as a finite-index subgroup of
$\Hom_{\qb}(E,E^2)=\Z^2$. A basis $f_1,f_2$ of $\LL$ gives the
evaluation map
\[
 f\colon E^2\longrightarrow A,\qquad
 (x,y)\longmapsto f_1(x)+f_2(y).
\]
Composing with $A\to E^2$ gives a matrix with independent
columns, so $f$ is an isogeny. Every isogeny from $E^2$ to $A$
is $fM$ for an integral matrix $M$ of nonzero determinant. Since
$\deg(fM)=(\det M)^2\deg f$, we have $\deg f=d_E(A)$.
Taking $M=\diag(n,1)$ realizes each positive square factor.

Write $B=\ker f$, $H=f^\vee\lambda f$ and $d=d_E(A)$. Use the
product polarization to view $H$ as a positive definite symmetric
integral matrix. We identify finite subgroups with their geometric
points. For the perfect alternating pairing $e_H$ on $\ker H$ we have
\begin{equation}\label{pair}
 \det H=d=|B|,\qquad B\subset\ker H,\qquad B=B^\perp.
\end{equation}
Indeed, $(\det H)^2=\deg H=(\deg f)^2$, and the polarization
pulls back from the quotient by $B$. Thus $B$ is isotropic and
has order $\sqrt{|\ker H|}$.

Conversely, a positive definite integral symmetric $H$ and an
isotropic $B\subset\ker H$ of order $\det H$ give a unique principal
polarization on $E^2/B$ pulling back to $H$. Indeed, in complex
uniformization the lattice $\Lambda$ is replaced by an overlattice
$\Lambda'$ with $\Lambda'/\Lambda=B$. Containment in $\ker H$
places $\Lambda'$ inside the dual of $\Lambda$ for the Riemann
form, and isotropy makes the form integral on $\Lambda'$. The index
$\det H$ makes it unimodular there. This yields the asserted
polarization, viewed as a homomorphism to the dual. Homomorphisms of
abelian varieties are unchanged by algebraically closed field
extension, so the polarization is defined over $\qb$. Uniqueness
gives descent whenever the form and quotient map are defined over
the ground field.

\begin{lem}\label{sat}
The columns of an isogeny with kernel $B$ form a basis of $\LL$
if and only if, for every prime $\ell$, the space
\[
 W_\ell=B[\ell]\subset V_\ell\otimes E[\ell],\qquad V_\ell=\F_\ell^2,
\]
contains no $v\otimes E[\ell]$ with $0\ne v\in V_\ell$.
\end{lem}
\begin{proof}
A linear combination of the columns kills $E[\ell]$ precisely when
it factors through $[\ell]$, equivalently when it belongs to
$\ell\LL$. The condition thus says that the columns are independent
modulo every prime, or that their index in $\LL$ is one.
\end{proof}

We always impose Lemma~\ref{sat} on quotient data. A change of
basis replaces $(H,B)$ by $(M^tHM,M^{-1}B)$ for $M\in\GL_2(\Z)$.
Two data sets give isomorphic polarized surfaces exactly when they
are related in this way. In fact a polarized isomorphism takes an
evaluation basis to a basis, and a change of basis induces the
required isomorphism of quotients by uniqueness of the polarization.

Let $\rho_n$ denote the action of $\GQ$ on $E[n]$, and let $c$ be
complex conjugation. We use the left Galois action, writing
$X^\sigma$ for the conjugate of $X$ by $\sigma$. The field of
moduli is contained in $K$ precisely when, for every $\sigma\in G_K$,
there is a matrix
\begin{equation}\label{transport}
 M_\sigma\in\Oh,\qquad M_\sigma(\sigma B)=B,\qquad
 \Oh=\{M\in\GL_2(\Z):M^tHM=H\}.
\end{equation}
In fact an isomorphism $\phi_\sigma\colon X^\sigma\to X$
determines $M_\sigma$ by $\phi_\sigma f^\sigma=fM_\sigma$.
Conversely, such a matrix induces $\phi_\sigma$ on the quotients.
The action preserving $W_\ell$ is $M_\sigma\otimes\rho_\ell(\sigma)$.

The field of moduli condition alone imposes no cocycle relation.
Since the entries of $M_\sigma$ are rational, the identity
$\phi_{\sigma\tau}=\phi_\sigma\circ{}^\sigma\!\phi_\tau$ is
equivalent to $M_{\sigma\tau}=M_\sigma M_\tau$. A $K$-model
gives a continuous homomorphism of this kind by the Galois action
on $\LL$. Conversely, a continuous homomorphism satisfying
\eqref{transport} gives effective descent. Indeed, we may pass to
a finite Galois extension over which the data are defined and
through which the homomorphism factors, and then apply descent
for projective varieties and their morphisms.

In particular, a real model gives a choice of $M_c$ satisfying
\begin{equation}\label{involution}
                         M_c^2=I.
\end{equation}
To see this, base change to $\C$ and take the isomorphism from
the conjugate surface supplied by the real model. The invariance
of homomorphisms of abelian varieties under algebraically closed
field extension identifies the complex homomorphism lattice with
$\LL$. The real descent isomorphism composed with its conjugate
is the identity, giving \eqref{involution} on this lattice.

The finite group $\Oh$ has a cyclic rotation subgroup. Integrality
of the trace gives rotation orders $1,2,3,4,6$, and every
orientation-reversing element is a reflection. Thus
\begin{equation}\label{orders}
 |\Oh/\{\pm I\}|\le6,\qquad
 \text{each element of this quotient has order at most three}.
\end{equation}
If $3\nmid d$, every $M\in\Oh$ satisfies $M^2=\pm I$. Indeed, an
isometry $R$ of order three would give, in the rational basis
$v,Rv$ for $v\ne0$, a Gram matrix with diagonal entries $a,a$ and
off-diagonal entry $-a/2$, since $I+R+R^2=0$. Its determinant
$3a^2/4$ has odd $3$-adic valuation. A rational change of basis
multiplies the determinant by a square, contradicting $3\nmid d$.
This also excludes order six.

\begin{lem}\label{top}
For a prime $\ell\mid d$ write $\ell^u,\ell^s$, with $u\le s$, for the
elementary divisors of $H$ over $\Z_\ell$. The $\ell$-primary part
$B_\ell$ of $B$ has exponent $\ell^s$. If $u<s$, then
$\ell^{s-1}B_\ell$ is a line generated by a pure tensor.
Consequently, if $v_\ell(d)$ is odd and the field of moduli is
contained in $K$, there is a $G_K$-stable line in $E[\ell]$.
\end{lem}
\begin{proof}
Set $D_\ell=(\ker H)_\ell$. If $\ell^{s-1}B_\ell=0$, then
$\ell^{s-1}D_\ell\subset B_\ell^\perp=B_\ell$ by \eqref{pair}.
In Smith coordinates $\ell^{s-1}D_\ell$ contains a full copy of
$E[\ell]$ on one axis, contradicting Lemma~\ref{sat}. This proves
the exponent assertion. If $u<s$, then $\ell^{s-1}D_\ell$ is
exactly $v\otimes E[\ell]$ for some nonzero $v$, so its nonzero
proper subspace $\ell^{s-1}B_\ell$ equals $v\otimes L$ for a line
$L$. Here $L\subset E[\ell]$ and both factor lines are unique. Equation~\eqref{transport}
therefore gives $\sigma L=L$ for $\sigma\in G_K$. Finally, if
$v_\ell(d)=u+s$ is odd then $u<s$.
\end{proof}

\begin{lem}\label{graph}
With $u,s$ as in Lemma~\ref{top}, suppose $W_\ell$ is the graph of an endomorphism $\alpha$ of
$E[\ell]$ with irreducible characteristic polynomial. Then
$u=s$, $H=\ell^s D$ with $\ell\nmid\det D$, and $B_\ell$ is
the graph of an endomorphism $U$ of $E[\ell^s]$ reducing to
$\alpha$. For $D=\sm abbh$, isotropy of this graph is equivalent to
\begin{equation}\label{iso}
                 a+b\tr U+h\det U\equiv0\pmod{\ell^s}.
\end{equation}
\end{lem}
\begin{proof}
The graph contains no nonzero pure tensor, so $u=s$ by
Lemma~\ref{top}. Projection of $B_\ell$ onto the first coordinate
is injective, since any nonzero kernel would have nonzero
$\ell$-torsion. Both groups have order $\ell^{2s}$, giving $U$.
On $E^2[\ell^s]$ the pairing $e_H$ is the product Weil pairing with
$D$ applied to the second argument. Indeed, if $E_0$ denotes
the Riemann form of the product polarization, the form of $H$
evaluated on periods $x,y$ divided by $\ell^s$ is
\[
  \ell^s E_0(x/\ell^s,Dy/\ell^s)=E_0(x,Dy)/\ell^s.
\]
The exponential of $2\pi i$ times this value gives the asserted
pairing, up to the common choice of sign convention. On the graph
the resulting operator on the second argument is
\[
 aI+b(U+U^\dagger)+hU^\dagger U,
\]
where the adjoint for a rank two alternating pairing is the
adjugate. In a symplectic basis this follows from the identity
$U^\dagger=J^{-1}U^tJ$, where $J=\sm0{-1}10$.
Hence $U+U^\dagger=(\tr U)I$ and
$U^\dagger U=(\det U)I$. Perfection gives \eqref{iso}. When $s>1$, restricting
$e_H$ to $W_\ell$ alone would lose this equation.
\end{proof}

\newpage
\section{Projective images and real descent}\label{images}

Let $P_{\ell,K}$ be the projective image of $G_K$ on $E[\ell]$.
When $K$ is totally real, $G_K$ contains every $\GQ$-conjugate of
$c$, because $c$ fixes every conjugate field of $K$ pointwise.

\begin{lem}\label{alternatives}
Suppose the field of moduli of $X$ is contained in $K$ and
$\ell\mid d$. At least one of the following holds.
\begin{enumerate}
\item $P_{\ell,K}$ fixes a line over $\F_\ell$.
\item It preserves an unordered pair of distinct geometric lines
defined as a pair over $\F_\ell$.
\item $|P_{\ell,K}|\le|\Oh/\{\pm I\}|$.
\end{enumerate}
\end{lem}
\begin{proof}
Identify tensors with $2\times 2$ matrices. The space $W_\ell$ is nonzero
and proper by Lemma~\ref{sat}. If it is a line, a rank-one
generator gives (1) by uniqueness of the factor lines. For an
invertible generator $T$, the matrix
$M_\sigma T\rho_\ell(\sigma)^t$ is proportional to $T$.
The projective class of $M_\sigma$ therefore determines that
of $\rho_\ell(\sigma)$, giving (3). For a
hyperplane apply the same reasoning to its annihilator under the
contragredient actions. A rank-one annihilator would put a plane
forbidden by Lemma~\ref{sat} in $W_\ell$.

If $\dim W_\ell=2$, restrict the determinant to $W_\ell$. If it
vanishes identically, two independent generators of rank one have
a common factor line, since otherwise their sum has rank two. The
first factor cannot be common by Lemma~\ref{sat}. A common second
factor gives (1). Otherwise the binary quadratic has one or two
distinct geometric projective zeros. A unique zero is rational,
giving (1) by its second factor. Two distinct zeros have distinct second factor lines,
since sharing a factor would force the determinant to vanish
identically. These lines form the pair in (2).
\end{proof}

\begin{cor}\label{surj}
If $\ell$ is odd and $\rho_\ell(\GQ)$ contains $\SL_2(\F_\ell)$,
then $\ell\nmid d$ for $X\in\XX_E(K)$ over any totally real $K$.
\end{cor}
\begin{proof}
Since $c^2=1$ and the cyclotomic determinant takes $c$ to $-1$,
we may take $\rho_\ell(c)=\diag(1,-1)$. Products of this matrix with its conjugates by upper and lower unipotents give
all upper and lower unipotents, since $2$ is invertible. Thus
$P_{\ell,K}$ contains $\PSL_2(\F_\ell)$, of order at least $12$.
A nontrivial unipotent has odd order and a unique geometric
eigenline. Two with different eigenlines rule out both (1) and
(2) of Lemma~\ref{alternatives}.
\end{proof}

For odd $p$ write $C_p$ for a nonsplit Cartan subgroup of
$\GL(E[p])$ and $N_p$ for its normalizer. Identify $E[p]$ with
the additive space of $\F_{p^2}$ so that $C_p$ acts by
multiplication. Its projective image is cyclic of order $p+1$.
The other coset of $C_p$ in $N_p$ acts on the Cartan algebra by
$z\mapsto z^p$ and on the projective Cartan by inversion.
In particular every element of $N_p\setminus C_p$ has trace
zero. Indeed, such an element acts as $x\mapsto ax^p$, whose
square is scalar, while the element itself is nonscalar.

\begin{prop}\label{nonsquare}
Let $K$ be totally real, let $p\ge11$ be prime, and suppose that
$\rho_p(\GQ)=N_p$. Assume that $p\mid d$ and that the field of
moduli of $X$ is contained in $K$. Then $W_p$ is the graph of
multiplication by some $\alpha\in\F_{p^2}\setminus\F_p$, and
\[
 H=p^sD,\qquad d=p^{2s}m,\qquad
 s\ge1,\qquad m=\det D,\qquad p\nmid m.
\]
If $X$ also admits a real model, then
$\leg{m}{p}=-1$. In this case there is a prime $\ell$ with
$v_\ell(m)$ odd and $(\ell/p)=-1$ for which $E$ admits a cyclic
$\ell$-isogeny over $K$.
\end{prop}
\begin{proof}
The matrix $\rho_p(c)$ has two distinct $\F_p$-rational eigenlines, so
it lies outside $C_p$. Products of its projective class with its
Cartan conjugates give all squares in the projective Cartan.
These products belong to $P_{p,K}$ by total reality.
Hence there is a $\sigma\in G_K$ for which $g=\rho_p(\sigma)$ is
in $C_p$ and has projective order $(p+1)/2>3$.

Let $t$ be the order of $M_\sigma$ modulo $\{\pm I\}$. Raising
$M_\sigma\otimes g$ to the power $t\le3$ shows that $W_p$ is
stable under $1\otimes g^t$. The nonscalar $g^t$ generates
$\F_{p^2}$ over $\F_p$. Thus $W_p$ is a line over $\F_{p^2}$ in
$(\F_{p^2})^2$. Lemma~\ref{sat} excludes all rational slopes and
the vertical line. Consequently
\[
 W_p=\{(x,\alpha x):x\in E[p]\},\qquad
                       \alpha\in\F_{p^2}\setminus\F_p.
\]
By Lemma~\ref{graph}, $H=p^sD$ and $m=\det D$ is prime to $p$.

Now assume that $X$ admits a real model. Choose $M_c$ as in
\eqref{involution}. If $M_c$ were scalar, $\rho_p(c)$ would
commute with $\alpha$, contrary to $\alpha^p\ne\alpha$.
The idempotents $(I\pm M_c)/2$ split $\Z_p^2$ into its two
eigenlines. In an eigenbasis we have $M_c=\diag(1,-1)$ and
$D$ becomes $\diag(a,h)$ with $a,h$ units. This change of basis
multiplies the determinant by a unit square.

Modulo $p$ the new slope $\beta$ is still in
$\F_{p^2}\setminus\F_p$, since the basis change acts on slopes by
a fractional linear transformation over $\F_p$. At level $p^s$
the transformed subgroup is again a graph. Indeed, the first
projection on the transformed subgroup is invertible modulo $p$,
hence invertible over $\Z/p^s\Z$. Thus we may apply \eqref{iso}
at level $p^s$ in the new basis before reducing the equation
modulo $p$.

By \eqref{transport} we have
$\rho_p(c)\beta\rho_p(c)^{-1}=-\beta$, so $\beta^p=-\beta$.
It follows that $w=\beta^2$ is in $\F_p^\times$ and is not a
square there, since otherwise $\beta$ would lie in $\F_p$.
The determinant of multiplication by $\beta$ is $-w$.
Equation~\eqref{iso} now gives
\[
                    a\equiv hw\pmod p,\qquad
                    ah\equiv h^2w\pmod p .
\]
Thus $m$ has square class $w$ modulo $p$.

As $m$ is positive, some prime $\ell$ with $(\ell/p)=-1$ occurs
to odd order in $m$. Lemma~\ref{top} gives a $G_K$-stable line
in $E[\ell]$.
\end{proof}

\section{Rational isogenies and auxiliary primes}\label{arith}

We record the arithmetic input with the small primes included.
The possible rational isogeny primes for non-CM elliptic curves
over $\Q$ are
\[
             \Sigma\cup\{11,17,37\},\qquad
                      \Sigma=\{2,3,5,7,13\}
\]
by Mazur \cite[Theorem~1 and the table on p.~129]{Ma} and
the rational point results summarized in \cite[\S\S1.5--1.7]{Z}
and \cite[\S2]{L1}. The extra primes $19,43,67,163$ in
Mazur's full list give only CM points away from the cusps.
For the three primes outside $\Sigma$ the complete lists of non-CM
$j$-invariants are given by \cite[Theorems~1.6, 1.10 and 1.11]{Z}.
\begin{equation}\label{jlist}
\begin{array}{c|ll}
 p&\multicolumn{2}{c}{j(E)}\\
\midrule
11 & -11^2 & -11\cdot131^3\\
17 & -17\cdot373^3/2^{17} & -17^2\cdot101^3/2\\
37 & -7\cdot11^3 & -7\cdot137^3\cdot2083^3
\end{array}
\end{equation}

\begin{lem}\label{imageslemma}
Suppose $p\ge11$ and $E$ has no rational $p$-isogeny. Then
$\rho_p(\GQ)$ is $\GL(E[p])$ or a nonsplit Cartan normalizer,
with one further possibility at $13$, namely projective image
$S_4$. At $13$ the nonsplit normalizer does not occur.
\end{lem}
\begin{proof}
For $p=11$ use \cite[Theorem~1.6]{Z}. For $p\ge17$ combine
\cite[Proposition~1.13]{Z} with \cite[Theorems~1.5 and 1.6]{FL},
which exclude the index-three alternative. For $p=13$ the maximal
subgroups in \cite[\S1.6]{Z} leave the two Cartan normalizers and
the exceptional subgroup. The first two are excluded by
\cite[Theorem~1.2 and Corollary~1.3]{BD1}. For the last subgroup,
Banwait and Cremona
\cite[Theorem~1.8 and Corollary~1.9]{BC} exhibited three
non-CM $j$-invariants with projective image $S_4$. The
determination of $X_{S_4}(13)(\Q)$ in
\cite[Theorem~1.1 and \S5.1]{BD2} shows that these exhaust the
non-CM possibilities.
\end{proof}

\subsection*{Frobenius tests}
For $j\in\Q\setminus\{0,1728\}$ write $j=A/B$ in lowest terms.
For a prime $q\ge5$ with $q\nmid AB(1728B-A)$, put
\begin{equation}\label{model}
\begin{aligned}
 k&=\frac{j}{1728-j}, & E_j&\colon y^2=x^3+3kx+2k,\\
 a_q(j)&=-\sum_{x\in\F_q}\leg{x^3+3kx+2k}{q}, &
 \Delta_q(j)&=a_q(j)^2-4q .
\end{aligned}
\end{equation}
Here $E_j$ has $j$-invariant $j$ and good reduction at $q$.
For any prime $\ell\ne q$, a lift of arithmetic Frobenius at $q$
has characteristic polynomial $T^2-a_q(j)T+q$ on the $\ell$-adic
Tate module of $E_j$. An elliptic curve over $\Q$ with the same
$j$ is a quadratic twist of $E_j$. On its Tate module the same
lift acts by the original matrix times a scalar sign, even if
the twist is ramified at $q$. All the tests below are invariant
under this change of sign.

\begin{lem}\label{auxiliary}
Suppose $p\ge11$ and $\rho_p(\GQ)=N_p$. For every prime $\ell$
the action of $\GQ$ on the lines of $E[\ell]$ has no orbit of
size one or two.
\end{lem}
\begin{proof}
An orbit of size one gives a rational cyclic isogeny. An orbit
of size two puts the image in a split Cartan normalizer. At
$\ell=2$ the complement of such an orbit is a singleton. For
$p>37$ the assertion follows from \cite[Theorem~1.1]{L1} and
\cite[Theorem~1.4]{L2}.

Now suppose $11\le p\le37$. The projective nonsplit Cartan acts
transitively on the $p+1$ lines of $E[p]$, so $\ell\ne p$ and
$E$ has no rational $p$-isogeny. Lemma~\ref{imageslemma}
excludes $p=13$. We are left with
\[
                       \mathcal P=\{11,17,19,23,29,31,37\}.
\]
Under the assumption of a small orbit, we construct a finite set
$\mathcal J$ that must contain $j(E)$.

\smallskip
\noindent\emph{An orbit of size one.}
If $\ell\notin\Sigma$, include the six entries of \eqref{jlist}.
If $\ell\in\Sigma$, then $p\notin\Sigma$, so
\cite[Proposition~2.1]{L1} gives $j(E)\in\Z$.
Use the parametrizations $j=f_\ell(t)/t$ of $X_0(\ell)$ in the
proof of \cite[Theorem~1.1]{L1}, with
\[
\begin{aligned}
 f_2(t)&=(t+16)^3,\\
 f_3(t)&=(t+27)(t+3)^3,\\
 f_5(t)&=(t^2+10t+5)^3,\\
 f_7(t)&=(t^2+5t+1)^3(t^2+13t+49),\\
 f_{13}(t)&=(t^4+7t^3+20t^2+19t+1)^3(t^2+5t+13).
\end{aligned}
\]
The polynomial $f_\ell(T)-jT$ is monic and integral. Its rational
roots are integers dividing $f_\ell(0)$. Include the values
$f_\ell(t)/t$ for all positive and negative divisors $t$ of this
constant term, discarding CM values throughout by
\cite[Table~1]{Z}. The respective numbers of distinct non-CM
values are $18,10,8,4,4$.

\smallskip
\noindent\emph{An orbit of size two.}
It remains to treat odd $\ell$. By \cite[Theorem~1.2]{BD1}
we have $\ell\in\{3,5,7\}$. As $\ell\ne p$, we have $j(E)\in\Z$
by \cite[Proposition~1.5]{L2}. We use the split Cartan
parametrizations $J_2,J_4,J_2$, respectively, in
\cite[\S\S1.2--1.4]{Z}. At level $3$ we multiply the parameter
in that reference by three. In each of the formulas below the
numerator is monic of higher degree than the denominator, so
$t$ is integral.

At level $3$ the formula $j=((t-9)(t+3)/t)^3$ implies
$t\mid27$, since $t-6-27/t$ must be integral.
At level $5$ we have
\[
 j=\frac{n^3}{b^5},\qquad
 n=(t^2-5)(t^2+5t+10)(t+5),\qquad b=t^2+5t+5.
\]
Since $n\equiv-25(2t+5)\pmod b$ and $(2t+5)^2=4b+5$, every prime
dividing $b$ is $5$. If $5\mid b$ then $5\mid t$ and $v_5(b)=1$.
Thus $b\in\{\pm1,\pm5\}$, and solving $(2t+5)^2=4b+5$
gives $t\in\{-5,-4,-3,-2,-1,0\}$.

At level $7$ we use the formula of \cite[\S1.4]{Z}, with the
factor $t$ in the numerator,
\[
\begin{aligned}
 j&=\frac{tn^3}{b^7},\qquad b=t^3-4t^2+3t+1,\\
 n&=(t+1)(t^2-5t+1)(t^2-5t+8)(t^4-5t^3+8t^2-7t+7).
\end{aligned}
\]
Put $R=t^2-4t+2$. We have $n\equiv49R\pmod b$ and $b=tR+t+1$.
Since $\gcd(t,b)=1$, every prime dividing $b$ divides $n$.
Such a prime other than $7$ would divide both $R$ and $t+1$,
which is impossible since $R(-1)=7$. If $7\mid b$, then
$b\equiv(t+1)^3\pmod7$ gives $t\equiv-1\pmod7$, and substitution
gives $b\equiv-7\pmod{49}$. Hence $b\in\{\pm1,\pm7\}$.
If $b\ne1$, then $t\mid b-1$. For $b=1$ the roots are $0,1,3$.
This leaves only $|t|\le8$ to test.

Evaluating these three maps at the indicated parameters and
retaining the integral non-CM values gives $-1728$ at level $3$,
$-5000$ at level $5$ and none at level $7$. This agrees with the
list in the proof of \cite[Theorem~1.4]{L2}.

\smallskip
\noindent\emph{Exclusion by Frobenius.}
The union $\mathcal J$ has $52$ elements. For each
$(j,p)\in\mathcal J\times\mathcal P$, Appendix~\ref{cert} gives
a prime $5\le q\le43$ with $q\nmid pAB(1728B-A)$ for which
\begin{equation}\label{witness}
 a_q(j)\not\equiv0\pmod p,\qquad \leg{\Delta_q(j)}{p}=1 .
\end{equation}
These are finite calculations by \eqref{model}. For instance,
when $j=4096$ and $p=31$, the prime $43$ gives $a_{43}=-6$ and
$\Delta_{43}=-136\equiv9^2\pmod{31}$.

For $j=j(E)$, the corresponding element of $\rho_p(\GQ)$ has
nonzero trace and two distinct eigenvalues in $\F_p$, even
after the possible scalar sign change for a twist. An element
of $C_p$ is scalar or has irreducible characteristic polynomial,
and every element of $N_p\setminus C_p$ has trace zero. This
contradicts $\rho_p(\GQ)=N_p$.
\end{proof}

\noindent\emph{Scope of the calculation.}
We use integrality only in the presence of the additional orbit.
In particular the proof does not require the general integral
point assertion for $X_{\rm ns}^+(p)$ in
\cite[Theorem~1.1]{BBM}. For a discussion of a gap in the proof
of that assertion, see \cite[after Claim~1.4]{FL} and
\cite[Remark~2.7]{Fu}.

\newpage
\section{The prime bound and its sharpness}\label{primebound}

We use the fact that a geometrically indecomposable principally
polarized abelian surface over a number field is the Jacobian of
a smooth genus two curve over that field. This follows from the
geometric classification and arithmetic Torelli, since every genus
two curve is hyperelliptic \cite[Proposition~4.1 and Theorem~4.2]{R}.

For a geometric polarized product $E_1\times E_2$, generators of
the two rank-one lattices $\Hom_{\qb}(E,E_i)$ give a basis in
which $H$ is diagonal with entries the two degrees. For every
$\ell\mid d$, one kernel on an axis has nonzero $\ell$-torsion.
Thus $W_\ell$ contains a nonzero pure tensor in every basis.

\begin{lem}\label{cyclic}
If $E$ has a rational isogeny of odd prime degree $q$, there is
a genus two curve $Y/\Q$ with $d_E(\Jac Y)=q$.
\end{lem}
\begin{proof}
Let $L\subset E[q]$ be its kernel. Take
\[
 H=\begin{pmatrix}2&1\\1&(q+1)/2\end{pmatrix},\qquad
 B=\ker(H\bmod q)\otimes L.
\]
The form is positive definite of determinant $q$. The subgroup
$B$ is rational, cyclic of order $q$ and isotropic in $\ker H$.
The quotient criterion \eqref{pair} and Lemma~\ref{sat} give a principal
polarization over $\Q$ and $d=q$. A polarized product would
force $H$ to represent one, since one of the two degrees would be
one. But its value at $(x,y)$ is
$((2x+y)^2+qy^2)/2$. If $y$ is odd the two terms in the
numerator contribute at least $1+q$. If $y$ is even and
$(x,y)\ne(0,0)$, the numerator is at least $4$. Thus the form
does not represent one, even for $q=3$. Arithmetic Torelli
now gives $Y$.
\end{proof}

\begin{prop}\label{allreal}
Let $K$ be totally real and suppose $\rho_p(\GQ)=N_p$ for a
prime $p\ge11$. There exists $X\in\XX_E(K)$ with $p\mid d$ if and
only if
\[
                 p\equiv 3\ \text{or}\ 5\pmod 8
                 \qquad\text{and}\qquad E(K)[2]\ne0 .
\]
In this case every such $d$ is divisible by $2p^2$, and a
genus two Jacobian over $K$ attains the value $2p^2$.
Every nonzero point of $E[2]$ has degree three over $\Q$.
\end{prop}
\begin{proof}
Lemma~\ref{auxiliary} implies that the three nonzero points of
$E[2]$ form a single orbit. Suppose first that $p\mid d$ for some
$X\in\XX_E(K)$. Take the $G_K$-stable line $L\subset E[\ell]$
from Proposition~\ref{nonsquare}. For every $\tau\in\GQ$ we
have $\tau^{-1}c\tau\in G_K$, so $c$ fixes $\tau L$. If $\ell$
is odd, $c$ fixes only its two eigenlines. This contradicts
Lemma~\ref{auxiliary}. Hence $\ell=2$, so $E(K)[2]\ne0$.
Moreover, $(2/p)=-1$ gives the stated congruence and $2p^2\mid d$.

Conversely, assume both conditions and choose a line
$L\subset E(K)[2]$. Let $\eps$ be the quadratic character of
$\GQ$ induced by $N_p/C_p$. Identify the twisted product
$E\times E^\eps$ geometrically with $E^2$. Since $1/2$ is
nonsquare modulo $p$, choose $z\in\F_{p^2}\setminus\F_p$
with $z^2=1/2$. Take
\[
 H=p\diag(1,2),\qquad
 B=\{(x,zx):x\in E[p]\}\oplus(\{0\}\times L).
\]
Conjugation by $\rho_p(\sigma)$ sends $z$ to $\eps(\sigma)z$,
since $z^p=-z$. The twist cancels this sign on the graph, and
acts trivially on two-torsion. Thus $B$ is defined over $K$.
The $p$-part is isotropic by \eqref{iso}, since
$1+2\det z=1+2(-1/2)=0$ in $\F_p$. The second summand is
cyclic and orthogonal to the first, and $|B|=\det H=2p^2$.
Thus \eqref{pair} and Lemma~\ref{sat} give a principal
polarization over $K$ with $d=2p^2$. As the graph contains
no nonzero pure tensor, the polarized surface is a Jacobian.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Assume (1) and suppose (2) fails. Corollary~\ref{surj}
rules out the full image. In the nonsplit normalizer case,
Proposition~\ref{allreal} would give a cubic subfield of $K$.
Lemma~\ref{imageslemma} leaves only $p=13$ with projective image
$S_4$. The image of $c$ is a nontrivial involution. The
determinant modulo squares gives the sign character of $S_4$,
since the cyclotomic character is surjective. As $-1$ is a
square modulo $13$, the class of $c$ is a double transposition.
Its conjugates generate the normal Klein four group $V$.
Total reality gives $V\subset P_{13,K}$.

If $P_{13,K}$ were a $2$-group, it would lie in a Sylow
$2$-subgroup of $S_4$. The inverse image of this Sylow subgroup
in $\GQ$ contains $G_K$ and has index three. Its fixed field
would therefore be a cubic subfield of $K$. Consequently
$P_{13,K}$ contains an element of order three, which together
with $V$ generates $A_4$.

This contradicts Lemma~\ref{alternatives}. Indeed, $A_4$ has
order $12$ and cannot fix a geometric line. A finite subgroup
of $\PGL_2$ fixing a point in characteristic $13$ and of order
prime to $13$ embeds in the multiplicative group via the linear
part of its affine action, so is cyclic. Nor can $A_4$ preserve
a pair of lines, since it has no quotient of order two and
would have to fix each line. This proves (2).
Lemma~\ref{cyclic} gives $(2)\Rightarrow(3)$, and a Jacobian
over $\Q$ as in (3) gives (1).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{bound}]
Theorem~\ref{main} and the rational isogeny list give the bound.
Lemma~\ref{cyclic} realizes all the odd primes. For $2$, take
$H=2I$ and the graph of an element $z$ of order three in
$\GL(E[2])\simeq S_3$. Since $\det z=1$, \eqref{iso} gives
isotropy. The polynomial $T^2+T+1$ is irreducible over $\F_2$.
Hence the graph has no nonzero pure tensor, giving $d=4$ and
indecomposability. Odd permutations conjugate $z$ to $z^{-1}$.
Swapping the two factors for odd permutations and acting trivially
for even ones gives a homomorphism as in \eqref{transport}, hence
a model over $\Q$.

\smallskip
\noindent\emph{An explicit Jacobian at the bound.}
In \eqref{example}, the polynomial $F(u)=u^3+317u^2+25283u-1$
has discriminant $-2^{26}5^3 7^2$. Since $F(0)\ne0$, the sextic
$F(x^2)$ has six simple roots. The two degree-two quotient maps
are
\[
 \pi_1(x,y)=(x^2,y)\in E,\qquad
 \pi_2(x,y)=(-1/x^2,y/x^3)\in E',
\]
where $E'\colon v^2=w^3+25283w^2-317w+1$.
The two cubic polynomials have equal discriminant. Using
$j=256(a^2-3b)^3/\operatorname{disc}(F)$ for a monic cubic
$F=u^3+au^2+bu+c$ gives the two entries of row $37$ of
\eqref{jlist}, in order. Both are non-CM by \cite[Table~1]{Z}.
The target of a rational $37$-isogeny from $E$ has a rational
dual isogeny, and its $j$-invariant differs from that of $E$,
since an endomorphism of $E$ cannot have degree $37$. Thus
there is a geometric isogeny $\phi\colon E\to E'$ of degree $37$.

For a root $r$ of $F$, the point $(r,0)$ corresponds to
$(-1/r,0)$ on $E'$. This Galois-equivariant bijection of the
nonzero points of order two is unique. Indeed $F$ has no root
modulo $3$ and has negative discriminant, so its Galois group
is $S_3$, with trivial centralizer in $S_3$. Every conjugate of
$\phi$ is $\pm\phi$ since $\Hom_{\qb}(E,E')$ has rank one.
Consequently $\phi[2]$ is the indicated bijection on nonzero
points. For two distinct roots $r,s$ of $F$, the pullbacks
under $\pi_1$ and $\pi_2$ of the corresponding differences of
points agree as divisors on $Y$. Indeed, the fiber over $(r,0)$
and the fiber over $(-1/r,0)$ both consist of $(\pm\sqrt r,0)$,
and similarly for $s$. The difference of any two distinct nonzero
points of $E[2]$ is the third. These differences therefore
generate $E[2]$. It follows that
\[
          f_1=\pi_1^*,\qquad g=\pi_2^*\phi
\]
agree on $E[2]$. Thus $f_1+g$ kills $E[2]$ and factors through
$[2]$, so $f_2=(f_1+g)/2$ lies in $\Hom_{\qb}(E,\Jac Y)$.
This is how the gluing along two-torsion
\cite[Propositions~3 and 4]{HLP} enters the minimum.

The involution $(x,y)\mapsto(-x,y)$ fixes $\pi_1$ and negates
$\pi_2$. The mixed terms $\pi_{1*}\pi_2^*$ and
$\pi_{2*}\pi_1^*$ therefore equal their own negatives and vanish.
Since $\pi_{i*}\pi_i^*=[2]$ and pushforward is dual to pullback,
the Gram matrices for the two pairs of homomorphisms are
\[
  H(f_1,g)=\begin{pmatrix}2&0\\0&74\end{pmatrix},
  \qquad H(f_1,f_2)=\begin{pmatrix}2&1\\1&19\end{pmatrix}.
\]
Their determinants are $148$ and $37$, respectively. The second
pair gives an isogeny of degree $37$. Since $37$ is squarefree,
the degree formula in \S\ref{sec:lattice} proves minimality.
\end{proof}

\begin{cor}\label{cubic}
There are infinitely many distinct $j$-invariants of non-CM
elliptic curves $E/\Q$ with no rational $11$-isogeny for which
there exist a totally real cubic field $K$ and a genus two curve
$Y/K$ with $d_E(\Jac Y)=242$. In particular, the cubic subfield
condition in Theorem~\ref{main} cannot be omitted.
\end{cor}
\begin{proof}
Use the model
\[
  C\colon y^2+y=x^3-x^2-7x+10
\]
of $X_{\rm ns}^{+}(11)$ and the map
$J\colon C\to\mathbf P^1$ of \cite[\S1.5]{Z}.
The point $P=(-8/9,91/27)$ lies on $C$, and substitution gives
\[
  j_*=J(P)=\frac{2672876978743335041728512000}{67^{11}}>1728 .
\]
This nonintegral rational number is not a CM invariant.
By \cite[Theorem~1.6(iv)]{Z}, the curve $E=E_{j_*}$ of
\eqref{model} has image $N_{11}$, so it has no rational
$11$-isogeny.

For an explicit cubic field, put $k=j_*/(1728-j_*)$ and take
$K=\Q(\alpha)$ for any root $\alpha$ of $F_*(X)=X^3+3kX+2k$.
Here $k<-1$, so the discriminant $-108k^2(k+1)$ is positive.
Also $k\equiv15\pmod {31}$, and $X^3+14X-1$ has no root
modulo $31$. Thus $K$ is totally real of degree three and
$(\alpha,0)\in E(K)[2]$. As $11\equiv3\pmod8$,
Proposition~\ref{allreal} gives the minimum $2\cdot11^2=242$.

Finally, $C(\Q)$ is infinite cyclic \cite[\S1.5]{Z}. By
compactness of $C(\R)$, differences of distinct rational points
can be chosen to approach the identity. Translating by $P$ gives
infinitely many rational points arbitrarily close to $P$.
The nonconstant map $J$ has finite fibers and is continuous
near $P$, so infinitely many distinct rational values of $J$
exceed $1728$. Discard the finitely many rational CM values.
Each remaining $j$ gives image $N_{11}$, and the cubic in
\eqref{model} has three real roots. By Proposition~\ref{allreal},
the field of any one root has degree three. Applying the same
proposition over that field proves the assertion, with $K$
allowed to vary with $j$.
\end{proof}

\section{The six rational \texorpdfstring{$j$}{j}-invariants}\label{six}

Fix $p\in\{11,17,37\}$ and $j(E)$ in row $p$ of \eqref{jlist}.
The rational isogeny kernel $L\subset E[p]$ is unique, since
the image contains all upper unipotents in suitable coordinates
\cite[\S\S1.5 and 1.7]{Z}. Let $K$ be totally real and
$X\in\XX_E(K)$.

\subsection{Frobenius data}
Use \eqref{model} and abbreviate $a_q(j)$ and $\Delta_q(j)$ to
$a_q$ and $\Delta_q$.
In Table~\ref{places} the column $p$ specifies the two possible
values of $j$. The row $\ell$ specifies the Tate module on
which we test Frobenius. In particular the primes $q,r$ in this
row must differ from $\ell$ but may equal $p$ if $\ell\ne p$.
For example, $q=37$ is allowed in row $7$, column $37$.
An entry $(q,r)$ means that
\[
             v_\ell(\Delta_q)=1,\qquad
                          \leg{\Delta_r}{\ell}=-1.
\]
On the diagonal only the valuation is needed. Each entry works
for both $j$-invariants in its column. The three diagonal
discriminants are $-88,-204,-1332$, respectively.
The largest modulus in
the sum \eqref{model} is $397$. The accompanying programs verify
this table and the absolute traces in \S\ref{twoprimary}.

\begin{table}[ht]
\caption{Frobenius primes for the six values in \eqref{jlist}.}
\label{places}
\centering
\begin{tabular}{crrr}
\toprule
$\ell$ & $p=11$ & $p=17$ & $p=37$\\
\midrule
$3$  & $(7,5)$    & $(19,23)$   & $(13,17)$\\
$5$  & $(19,23)$  & $(11,13)$   & $(19,13)$\\
$7$  & $(29,13)$  & $(11,13)$   & $(37,17)$\\
$11$ & $23$       & $(229,19)$  & $(53,13)$\\
$13$ & $(61,5)$   & $(29,7)$    & $(61,23)$\\
$17$ & $(13,7)$   & $67$        & $(59,13)$\\
$19$ & $(5,7)$    & $(7,11)$    & $(101,17)$\\
$23$ & $(47,7)$   & $(59,11)$   & $(233,13)$\\
$29$ & $(103,5)$  & $(53,7)$    & $(281,13)$\\
$31$ & $(307,5)$  & $(191,7)$   & $(191,17)$\\
$37$ & $(83,5)$   & $(127,7)$   & $397$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lem}\label{support}
Every prime divisor of $d$ belongs to $\{2,p\}$.
\end{lem}
\begin{proof}
For $\ell>37$ the image is surjective by
\cite[Theorem~1.1]{L1}. For odd $\ell\le37$ different from $p$,
the first place in Table~\ref{places} supplies a matrix with a
repeated eigenvalue modulo $\ell$ which is nonscalar there. In
fact the discriminant of a matrix scalar modulo $\ell$ is divisible
by $\ell^2$. Taking the $(\ell-1)$-st power gives a nonidentity
unipotent. The second place gives an element with no
$\F_\ell$-rational eigenline. Conjugating the unipotent by this element gives another
with a different fixed line. In the basis of their fixed lines
their powers give all upper and lower unipotents, so the image
contains $\SL_2(\F_\ell)$. Apply Corollary~\ref{surj}.
\end{proof}

Since $3\nmid d$, the observation after \eqref{orders} gives $M_\sigma^2=\pm I$.
Squaring $M_\sigma\otimes\rho_n(\sigma)$ separately for each $\sigma\in G_K$ shows that
\begin{equation}\label{square}
      1\otimes\rho_n(\sigma)^2\ \text{preserves }B[n]
                        \qquad(n\ge1).
\end{equation}

\subsection{The \texorpdfstring{$p$}{p}-primary kernel}

\begin{lem}\label{pbound}
One has
\[
          B_p=0,\qquad B_p=V_0\otimes L,\qquad\text{or}\qquad
          B_p=V_p\otimes L
\]
where $V_0$ is a line in $V_p$. In the middle case
$V_0=\ker(H\bmod p)$, and in the last case $p\mid H$ entrywise.
\end{lem}
\begin{proof}
Choose a $p$-adic eigenbasis $e_1,e_2$ of $c$ with
$L=\F_p e_1$ modulo $p$. We first produce in the image of $G_K$
modulo $p^2$ an element
\begin{equation}\label{lowerentry}
               I+pD,\qquad D_{21}\ne0\bmod p.
\end{equation}
Let $h$ be a Frobenius lift at the diagonal prime of
Table~\ref{places}, viewed on the Tate module. We use the
image of $\GQ$ for this lift and for $S$ below. Its reduction is
a nontrivial Jordan block with eigenline $L$. After division by
a unit scalar, it has the shape
\[
 \widetilde h=\begin{pmatrix}1+pa&b\\pu&1+pf\end{pmatrix}
                 \pmod {p^2},\qquad bu\not\equiv0\pmod p.
\]
Indeed $b$ is a unit by the Jordan condition and the discriminant
has valuation one, forcing $u$ to be a unit as well.

The rational image contains an element $S$ diagonal modulo $p$
with diagonal ratio $r=S_{11}/S_{22}\ne\pm1$ in $\F_p$, by the groups in
\cite[\S\S1.5 and 1.7]{Z}. For $p=11,17,37$ the respective lists give the ratios $4/6$,
$2/11$ and $2$ or their inverses. The upper unipotents allow the
upper-right entry to be cleared in our chosen basis. For an
integer $n\equiv r\bmod p$ the actual image element
$k=ShS^{-1}h^{-n}$ is scalar modulo $p$. Up to a unit scalar it
is $I+pD'$ modulo $p^2$, where
\[
                   D'_{21}=(r^{-1}-r)u\ne0\quad\text{in }\F_p.
\]
Indeed, write $S=(I+pR)S_0$ modulo $p^2$ with $S_0$ diagonal.
Conjugating $\widetilde h$ by $S_0$ gives lower-left entry
$pr^{-1}u$ modulo $p^2$. The remaining conjugation adds $p$
times a commutator with an upper unipotent, whose lower-left
entry is zero modulo $p$. For matrices reducing to upper
unipotents, the lower-left entry divided by $p$ is additive
modulo $p$ under multiplication. Thus $\widetilde h^{-n}$
contributes $-nu$ to $D'_{21}$.
The commutator $ckc^{-1}k^{-1}$ is a product of two conjugates
of complex conjugation, hence belongs to the image of $G_K$.
It has the form \eqref{lowerentry} with $D_{21}=-2D'_{21}$.

Modulo $p$ the image of $G_K$ contains the upper unipotents by
conjugating $c$ by the rational upper unipotents and taking products.
Write $Ne_2=e_1$ and $Ne_1=0$. Taking the square of $I+N$
in \eqref{square} and subtracting $I$ gives $2N$ in the second
factor. Thus $W_p$ is stable under $1\otimes N$. If $B_p$ has
exponent at least $p^2$, the nonzero subspace $p B[p^2]\subset W_p$
is also stable under $1\otimes N$, by the same argument on this
subspace. It meets the kernel of this nilpotent operator
nontrivially, so it contains some $v\otimes e_1$ with $v\ne0$.
Take
$b_0\in B[p^2]$ with $pb_0=v\otimes e_1$. Applying
\eqref{square} to \eqref{lowerentry} and subtracting $b_0$ gives
$2v\otimes De_1\in W_p$. Together these tensors contradict
Lemma~\ref{sat}. Therefore $B_p=W_p$.

Suppose $W_p$ contains $x\otimes e_1+y\otimes e_2$ with $y\ne0$.
It then contains $y\otimes e_1$, and $x,y$ are independent by
Lemma~\ref{sat}. Projection to the $e_2$ coefficient has image
contained in the space of $e_1$ coefficients of pure vectors
$v\otimes e_1\in W_p$. This latter space cannot have dimension
two, since subtraction would give $y\otimes e_2\in W_p$.
Thus the two displayed vectors span $W_p$. It follows that
$|B_p|=p^2$ and, by Lemma~\ref{top}, $H=pD_0$ with $D_0\in\GL_2(\Z_p)$.

Isotropy of the two generators in the pairing attached to $pD_0$
gives $y^tD_0y=0$ modulo $p$, by pairing $e_1$ with $e_2$.
On the other hand, \eqref{transport} for $c$ makes $\F_p y$ an
eigenline of $M_c$. If the eigenvalue on $y$ is $\eta$, the
action on $V_p/\F_p y$ is $-\eta$, by comparing the two
coefficients of $x\otimes e_1+y\otimes e_2$ and using the opposite
signs on $e_1,e_2$. By \eqref{involution} these are distinct
eigenvalues $1,-1$. Their lines are orthogonal for $D_0$,
so neither is isotropic since $D_0$ is nonsingular modulo $p$.
This contradiction proves $W_p\subset V_p\otimes L$. The
statements about $H$ now follow from $B_p\subset\ker H$ and
$v_p(\det H)=\dim W_p$.
\end{proof}

\subsection{The \texorpdfstring{$2$}{2}-primary kernel}\label{twoprimary}

\begin{lem}\label{twobound}
If $2\mid d$, then $B_2$ is the graph of one of the two elements
of order three in $\GL(E[2])$. In particular $v_2(d)=2$.
\end{lem}
\begin{proof}
For both entries of each row of \eqref{jlist}, formula
\eqref{model} gives the following absolute traces.
\[
\begin{array}{c|rr|rr}
p & q & |a_q| & r & |a_r|\\
\midrule
11 &5&1&7&2\\
17 &7&3&43&10\\
37 &23&3&19&6
\end{array}
\]
The odd trace at $q$ gives an element of order three modulo two.
Since $j<0$, the identity $c_6^2=(j-1728)\Delta$ gives negative
discriminant. The cubic defining $E[2]$ has one real root,
so $c$ acts as a transposition. Consequently the
rational image is $\GL_2(\F_2)=S_3$, and so is the image over
$K$, since it contains every conjugate of this transposition.

Since $3\nmid d$, the group $\Oh/\{\pm I\}$ has order at most
four. The proof of Lemma~\ref{alternatives} then excludes
dimensions one and three for $W_2$. In dimension two, any
rational zero of the restricted determinant would give an
invariant line or pair among the three rational lines, which
is impossible. The identically zero case is excluded as well.
Thus $W_2$ has no nonzero pure tensor and is the graph of an
endomorphism $z$ with characteristic polynomial $T^2+T+1$.
By Lemma~\ref{graph}, $B_2$ is a graph at level $2^s$.

Suppose $s\ge2$. Let $h$ act on $E[4]$ as a Frobenius lift at $r$
in the table. Since $a_r\equiv2\bmod4$ and $r\equiv3\bmod4$,
Cayley--Hamilton gives
\[
             h^2=I+2T\pmod4,\qquad T=h\bmod2 .
\]
Here $T$ is a transposition. Indeed $T^2=I$ and if $h=I+2D$
then $\tr D$ would be even, forcing $\det h\equiv1\bmod4$.
In expressions of the form $2T$ any lift of $T$ may be used.

Choose images $C_S,C_T$ of conjugates of $c$ modulo four reducing
to distinct transpositions $S,T$, respectively. The element
\[
                   g=h^2 C_S h^{-2} C_S^{-1}C_T
\]
belongs to the image of $G_K$, since all three factors
$h^2 C_S h^{-2}, C_S^{-1}, C_T$ are images of conjugates of $c$.
Putting $R=T+STS$ over $\F_2$ gives
\[
           g=(I+2R)C_T,\qquad g^2=I+2(R+TRT)=I+2T\pmod4.
\]
For the last identity, $STS$ is the third transposition, and
the sum of all three transposition matrices over $\F_2$ is zero.

Now $2B[4]=W_2$. Applying \eqref{square} to $g$ on $B[4]$ and
subtracting the identity shows that $1\otimes T$ preserves $W_2$.
It would follow that $Tz=zT$, impossible in $S_3$. Hence $s=1$.
\end{proof}

\section{Counting the polarized surfaces}\label{classes}

\begin{proof}[Proof of Theorem~\ref{count}]
By Lemmas~\ref{support}, \ref{pbound} and \ref{twobound}, write
\[
       d=4^a p^b,\qquad a\in\{0,1\},\quad b\in\{0,1,2\},\qquad
       H=2^a p^{\lfloor b/2\rfloor} D.
\]
Here $D$ is a positive definite integral symmetric matrix of
determinant one for $b=0,2$ and determinant $p$ for $b=1$.
In all cases the $p$-part of the kernel is determined by $H$,
namely
\begin{equation}\label{pkernel}
 B_p=
 \begin{cases}
 0& b=0,\\
 \ker(D\bmod p)\otimes L& b=1,\\
 V_p\otimes L& b=2 .
 \end{cases}
\end{equation}
Each of these groups is isotropic. For $b=1$ this follows from
cyclicity, and for $b=2$ the Weil pairing is trivial on
$L\times L$. Each also satisfies Lemma~\ref{sat} and is invariant
under the isometries of $D$.

\smallskip
\noindent\emph{The binary forms.}
Write $[u,v,w]$ for the matrix $\sm uvvw$. Choose a shortest
primitive vector and complete it to a basis. Adding a multiple of
the first vector to the second and changing a sign gives
$0\le2v\le u\le w$. Thus $3u^2\le4\det D$. Trying the possible
$u,v$ and setting $w=(\det D+v^2)/u$ gives the complete list
\begin{equation}\label{forms}
\begin{array}{c|lll}
\det D &\multicolumn{3}{c}{[u,v,w]}\\
\midrule
1 & [1,0,1]\\
11&[1,0,11]&[2,1,6]&[3,1,4]\\
17&[1,0,17]&[2,1,9]&[3,1,6]\\
37&[1,0,37]&[2,1,19]&
\end{array}
\end{equation}
The minima $u$ distinguish all forms within a row. Indeed the
inequalities on $u,v,w$ give the lower bound
$u(x^2-|xy|+y^2)$ for the value at $(x,y)$.

If $a=0$, each entry in the relevant row gives exactly one class.
The data \eqref{pkernel} descend directly to $\Q$. The diagonal
forms give the products $E^2$, $E\times(E/L)$ and $(E/L)^2$ with
their product polarizations for $b=0,1,2$, respectively.
For $b=1$ the underlying unpolarized surface is always
$E\times(E/L)$. Indeed, an element of $\SL_2(\Z)$ carries the
line $\ker(D\bmod p)$ to the second coordinate line, since
$\SL_2(\Z)$ surjects onto $\SL_2(\F_p)$. Thus this part of the
count concerns principal polarizations on the product studied
in \cite[\S3]{T}. Every nondiagonal form in that row has
minimum greater than one, excluding a polarized product as in
Lemma~\ref{cyclic}.

\smallskip
\noindent\emph{The graph at two.}
Let $a=1$. The only possibilities for $B_2$ are the graphs of
$z,z^{-1}$, where $z$ has order three. Equation~\eqref{iso} is
now exactly
\begin{equation}\label{parity}
                         u+v+w\equiv0\pmod2,
\end{equation}
since $z$ has trace and determinant one over $\F_2$.
The action on these two graphs of a matrix $\sm ijkl$ reduced
modulo two is the fractional linear action
$x\mapsto(k+lx)/(i+jx)$ on $\F_4\setminus\F_2$. Its kernel in
$\GL_2(\F_2)$ is the subgroup of order three, since interchange
of coordinates sends $x$ to $x^{-1}$. As $\rho_2(G_K)=S_3$,
condition \eqref{transport} requires an isometry of $D$ reducing
to a transposition. If there is such an isometry the two graphs
yield the same geometric class.

For $D=I$ interchange of coordinates works. In every row of
prime determinant the only shortest vectors are $\pm(1,0)$,
as follows from $w>u$ and $2v\le u$. Up to sign a nonidentity
isometry fixing the first vector must be $\sm1{2v/u}0{-1}$,
by preservation of the scalar product with that vector. For
$[1,0,p]$ it reduces to the identity. For $[3,1,w]$ it is
not integral. For $[2,1,w]$ it gives a transposition. Condition
\eqref{parity} then holds precisely for $w=9,19$ among the
three entries in \eqref{forms}.

In each surviving case the indicated isometry is an involution.
Use it for the odd permutations under $\rho_2$ and use the identity
for the even ones. This gives a homomorphism satisfying
\eqref{transport} over $\Q$, including on the invariant group
\eqref{pkernel}. The primary parts are orthogonal and their orders
multiply to $\det H$. By \eqref{pair} and Lemma~\ref{sat} these
data yield a principally polarized surface over $\Q$ with the
specified minimum. Each such surface is geometrically
indecomposable because $W_2$ contains no nonzero pure tensor.
Counting the entries and applying arithmetic Torelli gives the
table and the asserted Jacobians.
\end{proof}

\section{The uniformity criterion and descent}\label{imag}

For $p>37$, Furio and Lombardo \cite[Theorem~1.5]{FL} leave
two possible images for $\rho_p$. In the nonsplit case let $\eps$
denote the quadratic character defined by $N_p/C_p$, as in
Proposition~\ref{allreal}. Let $n_p(E)$ count geometric isomorphism classes of principally
polarized surfaces $(A,\lambda)$ in the isogeny class of $E^2$
with field of moduli $\Q$ and $d_E(A)=p^2$. We impose no real
model condition.

\begin{prop}\label{countimag}
For $p>37$ one has
\[
 n_p(E)=
 \begin{cases}
  0 & \rho_p(\GQ)=\GL(E[p]),\\[2pt]
  \displaystyle\frac{p-\leg{-1}{p}}{4} & \rho_p(\GQ)=N_p .
 \end{cases}
\]
In the first case $p\nmid d_E(A)$ for every principally polarized
surface in this isogeny class with a model over $\Q(i)$. In the
second case every class counted is a Jacobian over $\Q(i)$ and
has no real model.
\end{prop}
\begin{proof}
In the surjective case, over either $\Q$ or $\Q(i)$ the projective
image has index at most two in $\PGL_2(\F_p)$. It contains every
unipotent, since each has odd order. In particular it contains
$\PSL_2(\F_p)$, and two unipotents with different eigenlines
exclude an invariant line or pair as in Corollary~\ref{surj}.
Lemma~\ref{alternatives} excludes $p\mid d$ in either case.

Suppose the image is $N_p$ and take a class counted by $n_p(E)$.
Apply the first assertion of Proposition~\ref{nonsquare} with
$K=\Q$, which requires only the field of moduli condition.
Since $d=p^2$, we have $s=1$ and $H=pD$ with $\det D=1$.
By Lemma~\ref{graph}, the whole kernel is the graph of a
nonscalar slope $z\in\F_{p^2}$. By \eqref{forms} we can choose
coordinates with $D=I$. The slope remains nonscalar under this
change, and \eqref{iso} gives $z^{p+1}=-1$.

Conversely, take any such $z$ and its graph, as in
\cite[Lemmas~4.1--4.2]{T}. It gives a principally polarized
surface of minimum $p^2$ by Lemmas~\ref{sat} and \ref{graph}.
The absence of nonzero pure tensors gives indecomposability. A Galois
conjugate of the slope is $z$ or $z^p=-1/z$. The rotation
$J=\sm0{-1}10$ takes the latter graph to the former, so the
field of moduli is $\Q$. We recall the orbit calculation of
\cite[Lemma~4.2(ii)]{T} in these coordinates. The signed
permutation matrices are all the isometries of $pI$. Their actions on slopes are
$x\mapsto\pm x,\pm1/x$. The four values are distinct. Indeed, $z^2=1$ would make $z$
scalar, while $z^2=-1$ would give $z^p=-z$ and norm one.
Since $\eps(c)=-1$, only $\pm J$ carry the graph of $z^p$ back
to that of $z$, and both square to $-I$.
Equation~\eqref{involution} rules out a real model. There are
$p+1$ elements of norm $-1$, of which $1+\leg{-1}{p}$ are
scalars. Dividing the remaining number by four gives the formula.

Let $\Q(\sqrt e)$ be the quadratic field cut out by the character
$\eps$ of $N_p/C_p$. Since $\eps(c)=-1$, we take $e<0$.
Choose $t$ with $t^4=e$. For $\sigma\in G_{\Q(i)}$ define
$\chi(\sigma)\in\Z/4\Z$ by
$i^{\chi(\sigma)}=\sigma(t)/t$. This is a continuous character
and $(-1)^{\chi(\sigma)}=\eps(\sigma)$. The matrices
$J^{\chi(\sigma)}$ give a homomorphism satisfying
\eqref{transport}. The descended polarization therefore gives
a genus two curve over $\Q(i)$. This proves the proposition.
\end{proof}

\begin{proof}[Proof of the uniformity criterion]
By \cite[Theorem~1.5]{FL} and Proposition~\ref{countimag},
failure of surjectivity gives $n_p(E)>0$ and hence (3). Clearly
(3) implies (2). In the surjective case the proposition rules
out (2).
\end{proof}

\subsection*{The obstruction to descent}
When the hyperelliptic involution is the only nonidentity
automorphism of a geometric genus two curve, Mestre \cite{Me}
expresses the descent obstruction by a conic. See also
\cite[Theorem~3]{CQ}. Here we obtain a conic from the Cartan
character.

\begin{cor}\label{fields}
Suppose $p>37$ and $\rho_p(\GQ)=N_p$. Let $\Q(\sqrt e)$ be as
above. For each class counted by $n_p(E)$ and each number field
$K$, the following are equivalent.
\begin{enumerate}
\item The polarized surface admits a model over $K$.
\item The corresponding genus two curve admits a model over $K$.
\item There exist $x,y\in K$ with $x^2+y^2=e$.
\end{enumerate}
\end{cor}
\begin{proof}
Arithmetic Torelli gives the equivalence of (1) and (2).
In the coordinates of Proposition~\ref{countimag}, the
stabilizer of the graph of $z$ among the signed permutation
matrices is $\{\pm I\}$, and only $\pm J$ transport the graph of
$z^p$ back to it. Thus the geometric polarized automorphism
group is $\{\pm I\}$. A $K$-model induces a continuous action on
$\Hom_{\qb}(E,A)$, so in \eqref{transport} we can take the
matrices to be a homomorphism with values in $\langle J\rangle$.
Conversely, any such homomorphism compatible with the graphs
gives descent. Hence (1) holds precisely when $\eps|_{G_K}$
lifts through $\Z/4\Z\to\Z/2\Z$.

If $\sqrt e\in K$, the character is trivial and (3) holds.
Otherwise a lift amounts to embedding $L=K(\sqrt e)$ in a cyclic
quartic extension of $K$. We recall the sum of two squares
criterion \cite[\S1.2, p.~476]{CDO}.

Let $\tau$ generate $\Gal(L/K)$. In a cyclic quartic extension
$L(\sqrt\gamma)/K$ with generator $\sigma$, the ratio
$\beta=\sigma(\sqrt\gamma)/\sqrt\gamma$ lies in $L$ because
$\sigma^2$ negates both numerator and denominator.
Consequently $\tau(\beta)\beta=-1$. Writing $\beta=a+b\sqrt e$
gives $a^2-eb^2=-1$. If $b\ne0$, then
$e=(a/b)^2+(1/b)^2$. If $b=0$, then $a^2=-1$ and
$e=((e+1)/2)^2+(a(e-1)/2)^2$.

Conversely, if $e=x^2+y^2$, then $y\ne0$ since $e$ is nonsquare.
Set
\[
 \gamma=e+x\sqrt e,\qquad \beta=(\sqrt e-x)/y .
\]
We have $\tau(\gamma)/\gamma=\beta^2$ and
$\tau(\beta)\beta=-1$. Thus $\gamma$ is nonsquare in $L$,
since $\gamma=u^2$ would give $\beta=\pm\tau(u)/u$ of norm
one. Extending $\tau$ by $\sqrt\gamma\mapsto\beta\sqrt\gamma$
gives an automorphism of order four of $L(\sqrt\gamma)$ over
$K$, as required.
\end{proof}

For fixed $(E,p)$ all these classes have the same obstruction.
Since $e<0$, it persists over $\R$. Over $\Q(i)$ take
$x=(e+1)/2$ and $y=(e-1)/(2i)$. Thus the real bound in
Corollary~\ref{bound} leaves open the existence of the image
$N_p$. Excluding the corresponding curves over $\Q(i)$ for all
$E/\Q$ and all $p>37$ is precisely the sharp uniformity conjecture.

\clearpage
\appendix
\section{Frobenius witnesses}\label{cert}

For each of the $52$ values of $j$ in the proof of
Lemma~\ref{auxiliary}, the column headed by $p$ gives a prime
$q$ satisfying \eqref{witness}. If two $j$-invariants appear on
the same line, the listed primes work for both. We write
$X_{\rm s}^{+}(\ell)$ for the modular curve attached to the
normalizer of a split Cartan subgroup at level $\ell$.

\medskip
\begin{center}
\small
\setlength{\tabcolsep}{3.7pt}
\begin{tabular}{@{}lrr@{\quad}rrrrrrr@{}}
\toprule
Curve & \multicolumn{2}{c}{$j$-invariants} &
 $11$ & $17$ & $19$ & $23$ & $29$ & $31$ & $37$\\
\midrule
$X_0(2)$ & $-64$ &  & 17 & 5 & 17 & 11 & 5 & 17 & 5\\
 & $128$ &  & 19 & 19 & 7 & 11 & 17 & 7 & 7\\
 & $-432$ &  & 17 & 13 & 7 & 11 & 11 & 7 & 7\\
 & $-1372$ &  & 17 & 11 & 11 & 19 & 17 & 13 & 13\\
 & $2000$ & $1098500$ & 7 & 19 & 11 & 11 & 7 & 7 & 11\\
 & $2048$ & $78608$ & 7 & 13 & 23 & 11 & 7 & 7 & 11\\
 & $2916$ &  & 7 & 5 & 13 & 19 & 5 & 7 & 5\\
 & $3456$ &  & 7 & 5 & 13 & 11 & 5 & 7 & 5\\
 & $4913$ & $16974593$ & 19 & 41 & 11 & 11 & 31 & 43 & 11\\
 & $10976$ &  & 19 & 5 & 11 & 11 & 5 & 13 & 5\\
 & $23328$ &  & 7 & 19 & 13 & 11 & 7 & 7 & 11\\
 & $238328$ &  & 17 & 23 & 17 & 11 & 11 & 17 & 11\\
 & $1000188$ &  & 17 & 13 & 17 & 11 & 11 & 19 & 11\\
 & $4096766$ &  & 17 & 5 & 7 & 19 & 5 & 7 & 5\\
 & $4293378$ &  & 7 & 19 & 13 & 19 & 7 & 7 & 13\\
\addlinespace[2pt]
$X_0(3)$ & $-208$ & $-368484688$ & 19 & 19 & 7 & 5 & 17 & 5 & 5\\
 & $432$ & $-316368$ & 7 & 11 & 11 & 5 & 7 & 5 & 5\\
 & $1792$ & $406749952$ & 23 & 11 & 13 & 5 & 11 & 5 & 5\\
 & $2160$ & $16541040$ & 7 & 11 & 13 & 13 & 7 & 7 & 23\\
 & $6912$ &  & 13 & 11 & 7 & 5 & 11 & 5 & 5\\
 & $790272$ &  & 13 & 11 & 13 & 5 & 11 & 5 & 5\\
\addlinespace[2pt]
$X_0(5)$ & $64$ & $-23788477376$ & 5 & 5 & 11 & 5 & 17 & 37 & 11\\
 & $1600$ & $-2194880$ & 7 & 11 & 17 & 11 & 7 & 7 & 13\\
 & $4096$ & $38477541376$ & 7 & 5 & 41 & 7 & 5 & 43 & 5\\
 & $102400$ & $27258880$ & 7 & 19 & 23 & 19 & 7 & 7 & 17\\
\addlinespace[2pt]
$X_0(7)$ & $999$ & $-371323264041$ & 5 & 5 & 11 & 5 & 7 & 7 & 11\\
 & $21609$ & $1168429123449$ & 5 & 5 & 13 & 5 & 17 & 13 & 13\\
\addlinespace[2pt]
$X_0(13)$ & $576$ & $-39091613782464$ & 17 & 5 & 7 & 17 & 5 & 7 & 5\\
 & $2101248$ & $2045023375454208$ & 29 & 11 & 7 & 11 & 17 & 7 & 7\\
\addlinespace[2pt]
$X_{\rm s}^{+}(3)$ & $-1728$ &  & 7 & 7 & 17 & 5 & 11 & 5 & 5\\
\addlinespace[2pt]
$X_{\rm s}^{+}(5)$ & $-5000$ &  & 7 & 11 & 23 & 11 & 7 & 7 & 41\\
\addlinespace[2pt]
$X_0(11)$ & $-121$ & $-24729001$ & 5 & 5 & 13 & 5 & 7 & 7 & 19\\
\addlinespace[2pt]
$X_0(17)$ & $-882216989/131072$ & $-297756989/2$ & 7 & 7 & 23 & 7 & 11 & 13 & 23\\
\addlinespace[2pt]
$X_0(37)$ & $-9317$ & $-162677523113838677$ & 19 & 23 & 13 & 19 & 17 & 13 & 13\\
\bottomrule
\end{tabular}
\end{center}
\medskip
\noindent
For each entry, write $j=A/B$ in lowest terms and check
$q\nmid pAB(1728B-A)$. Compute $a_q(j)$ by \eqref{model} and
reduce both $a_q(j)$ and $\Delta_q(j)$ modulo $p$. The first
residue is nonzero and the second belongs to
$\{u^2:1\le u\le (p-1)/2\}$ modulo $p$. The accompanying file
\texttt{witnesses.csv} records the trace, the discriminant and
a square root for each of the $364$ pairs. The verification
programs also check these traces by counting points directly.

\section*{Disclosure of AI use}
ChatGPT was used to formulate the mathematical questions, generate all proofs, and review and check the results presented in this paper. The author claims no intellectual credit for the AI-generated mathematical contributions and assumes responsibility for the manuscript’s final content.


\clearpage
\begin{thebibliography}{BDMTV2}

\bibitem[BBM]{BBM}
A. Bajolet, Yu. Bilu and B. Matschke,
\emph{Computing integral points on $X_{\mathrm{ns}}^+(p)$},
Algebra Number Theory \textbf{15} (2021), 569--608, \arp{1212.0665v4}.

\bibitem[BDMTV1]{BD1}
J. S. Balakrishnan, N. Dogra, J. S. M\"uller, J. Tuitman and J. Vonk,
\emph{Explicit Chabauty--Kim for the split Cartan modular curve of
level 13}, Ann. of Math. (2) \textbf{189} (2019), 885--944,
\arp{1711.05846}.

\bibitem[BDMTV2]{BD2}
J. S. Balakrishnan, N. Dogra, J. S. M\"uller, J. Tuitman and J. Vonk,
\emph{Quadratic Chabauty for modular curves: algorithms and examples},
Compos. Math. \textbf{159} (2023), 1111--1152, \arp{2101.01862}.

\bibitem[BC]{BC}
B. S. Banwait and J. E. Cremona,
\emph{Tetrahedral elliptic curves and the local-global principle for
isogenies}, Algebra Number Theory \textbf{8} (2014), 1201--1229,
\arp{1306.6818v3}.

\bibitem[BP]{BP}
Yu. Bilu and P. Parent,
\emph{Serre's uniformity problem in the split Cartan case},
Ann. of Math. (2) \textbf{173} (2011), 569--584,
\doinum{10.4007/annals.2011.173.1.13}.

\bibitem[BPR]{BPR}
Yu. Bilu, P. Parent and M. Rebolledo,
\emph{Rational points on $X_0^+(p^r)$},
Ann. Inst. Fourier (Grenoble) \textbf{63} (2013), 957--984,
\doinum{10.5802/aif.2781}.

\bibitem[CQ]{CQ}
G. Cardona and J. Quer,
\emph{Field of moduli and field of definition for curves of genus $2$},
in \emph{Computational Aspects of Algebraic Curves},
World Sci. Publ., Hackensack, NJ, 2005, 71--83, \arp{math/0207015}.

\bibitem[CDO]{CDO}
H. Cohen, F. Diaz y Diaz and M. Olivier,
\emph{Counting cyclic quartic extensions of a number field},
J. Th\'eor. Nombres Bordeaux \textbf{17} (2005), 475--510,
\doinum{10.5802/jtnb.503}.

\bibitem[Dj]{Dj}
M. Djukanovi\'c, \emph{Families of split Jacobians with isogenous
components}, J. Th\'eor. Nombres Bordeaux \textbf{37} (2025),
no.~1, 49--77, \doinum{10.5802/jtnb.1312}.

\bibitem[FK]{FK}
G. Frey and E. Kani,
\emph{Curves of genus $2$ covering elliptic curves and an arithmetical
application}, in \emph{Arithmetic Algebraic Geometry},
Progr. Math. \textbf{89}, Birkh\"auser Boston, Boston, MA, 1991,
153--176.

\bibitem[Fu]{Fu}
L. Furio, \emph{Effective bounds for adelic Galois representations
attached to elliptic curves over the rationals},
Ann. Inst. Fourier (Grenoble), to appear, \arp{2412.10340v5}.

\bibitem[FL]{FL}
L. Furio and D. Lombardo,
\emph{Serre's uniformity question and proper subgroups of
$C_{\mathrm{ns}}^+(p)$}, Algebra Number Theory, to appear,
\arp{2305.17780v2}.

\bibitem[GHR]{GHR}
A. G\'elin, E. W. Howe and C. Ritzenthaler,
\emph{Principally polarized squares of elliptic curves with field of
moduli equal to $\Q$}, Open Book Ser. \textbf{2} (2019), 257--274,
\arp{1806.03826}.

\bibitem[HLP]{HLP}
E. W. Howe, F. Lepr\'evost and B. Poonen,
\emph{Large torsion subgroups of split Jacobians of curves of genus
two or three}, Forum Math. \textbf{12} (2000), 315--364,
\arp{math/9809210v1}.

\bibitem[La]{La}
H. Lange, \emph{Principal polarizations on products of elliptic
curves}, in \emph{The Geometry of Riemann Surfaces and Abelian
Varieties}, Contemp. Math. \textbf{397}, Amer. Math. Soc.,
Providence, RI, 2006, 153--162, \arp{math/0508458v1}.

\bibitem[LFL]{LFL}
S. Le Fourn and P. Lemos,
\emph{Residual Galois representations of elliptic curves with image
contained in the normaliser of a nonsplit Cartan},
Algebra Number Theory \textbf{15} (2021), 747--771, \arp{2002.02714v2}.

\bibitem[Le1]{L1}
P. Lemos, \emph{Serre's uniformity conjecture for elliptic curves
with rational cyclic isogenies}, Trans. Amer. Math. Soc.
\textbf{371} (2019), 137--146, \arp{1702.01985v2}.

\bibitem[Le2]{L2}
P. Lemos, \emph{Some cases of Serre's uniformity problem},
Math. Z. \textbf{292} (2019), 739--762, \arp{1808.03110v3}.

\bibitem[Ma]{Ma}
B. Mazur, \emph{Rational isogenies of prime degree},
with an appendix by D. Goldfeld, Invent. Math. \textbf{44} (1978),
129--162, \doinum{10.1007/BF01390348}.

\bibitem[MSD]{MSD}
B. Mazur and H. P. F. Swinnerton-Dyer,
\emph{Arithmetic of Weil curves},
Invent. Math. \textbf{25} (1974), 1--61, \doinum{10.1007/BF01389997}.

\bibitem[Me]{Me}
J.-F. Mestre, \emph{Construction de courbes de genre $2$ \`a partir
de leurs modules}, in \emph{Effective Methods in Algebraic Geometry},
Progr. Math. \textbf{94}, Birkh\"auser Boston, Boston, MA, 1991,
313--334.

\bibitem[Ri]{R}
C. Ritzenthaler, \emph{Optimal curves of genus 1, 2 and 3},
Publ. Math. Besan\c con Alg\`ebre Th\'eorie Nr. (2011),
99--117, \href{https://doi.org/10.5802/pmb.a-137}{doi:10.5802/pmb.a-137}.

\bibitem[RS]{RS}
J. Rosen and A. Shnidman, \emph{N\'eron--Severi groups of product
abelian surfaces}, \arp{1402.2233v2} (2014).

\bibitem[Se72]{S72}
J.-P. Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre
fini des courbes elliptiques}, Invent. Math. \textbf{15} (1972),
259--331, \doinum{10.1007/BF01405086}.

\bibitem[Se81]{S81}
J.-P. Serre, \emph{Quelques applications du th\'eor\`eme de
densit\'e de Chebotarev}, Publ. Math. Inst. Hautes \'Etudes Sci.
\textbf{54} (1981), 123--201, \doinum{10.1007/BF02698692}.

\bibitem[T]{T}
G. C. \c Turca\c s, \emph{On Serre's uniformity question and the
Bombieri--Lang conjecture}, \arp{2612.13015v2} (2026).

\bibitem[Z1]{Z}
D. Zywina, \emph{On the possible images of the mod $\ell$
representations associated to elliptic curves over $\Q$},
\arp{1508.07660v1} (2015).

\bibitem[Z2]{ZI}
D. Zywina,
\emph{Possible indices for the Galois image of elliptic curves over
$\Q$}, preprint (2022), \arp{1508.07663v2}.
\end{thebibliography}
\end{document}